\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage{tikz}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{petersen-complex-flow}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{petersen-complex-flow}{Author block patch failed}{}}
\makeatother
\usepackage{array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{petersen-complex-flow}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{petersen-complex-flow}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{petersen-complex-flow}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{petersen-complex-flow}{Margin overlay patch failed}{}}
\makeatother

\expandafter\def\csname paper@Ga25\endcsname{%
  Luk\'a\v{s} G\'aborik.
  \href{https://fmph.uniba.sk/fileadmin/fmfi/studentska_vedecka_konferencia/zbierka2025/svk2025_zbornik.pdf\#page=280}{\emph{Flow triangulations of cubic graphs}}.
  In \emph{Proceedings of the Student Science Conference 2025},
  Comenius University, Bratislava, 2025, pp.~270--278.}
\expandafter\def\csname paper@Is75\endcsname{%
  Rufus Isaacs.
  \href{https://doi.org/10.1080/00029890.1975.11993805}{\emph{Infinite families
  of nontrivial trivalent graphs which are not Tait colorable}}.
  Amer. Math. Monthly \textbf{82} (1975), 221--239.}
\expandafter\def\csname paper@MMRT23\endcsname{%
  Davide Mattiolo, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Gloria Tabarelli.
  \href{https://doi.org/10.1007/s40879-023-00694-1}{\emph{On $d$-dimensional
  nowhere-zero $r$-flows on a graph}}. Eur. J. Math. \textbf{9} (2023),
  Art.~101. Preprint arXiv:2304.14231v1.}
\expandafter\def\csname paper@MMRT24\endcsname{%
  Davide Mattiolo, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Gloria Tabarelli.
  \href{https://doi.org/10.1002/jgt.23075}{\emph{A lower bound for the
  complex flow number of a graph: a geometric approach}}.
  J. Graph Theory \textbf{106} (2024), 239--256.}
\expandafter\def\csname paper@MR26\endcsname{%
  Davide Mattiolo and Jozef Rajn\'ik.
  \href{https://arxiv.org/abs/2607.29127}{\emph{On the $2$-dimensional flow
  number of the Flower snarks}}. Preprint arXiv:2607.29127v1 (2026).}
\expandafter\def\csname paper@Th14\endcsname{%
  Carsten Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{\emph{Group flow, complex
  flow, unit vector flow, and the $(2+\varepsilon)$-flow conjecture}}.
  J. Combin. Theory Ser. B \textbf{108} (2014), 81--91.}
\newcommand{\R}{\mathbb R}
\newcommand{\phic}{\phi_{\mathbb C}}
\newcommand{\rad}{\rho}
\title[Graph Puzzles V.2-preview: The complex flow number of the Petersen graph]
{Graph Puzzles V.2-preview: The complex flow number of the Petersen~graph}
\author{Nikolay Ulyanov + AI-Slop}
\date{11 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.2-preview: The complex flow number of the Petersen graph},
  pdfsubject={GP V.2: The complex flow number of the Petersen graph},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove that the complex flow number of the Petersen graph is
$1+\sqrt{7/3}$, as conjectured by Mattiolo, Mazzuoccolo, Rajn\'ik and
Tabarelli. The optimal flow is unique up to graph automorphisms,
positive scaling and orthogonal maps of the plane. We find a nine-cycle
whose chords force threefold symmetry of the flow polygon. Replacing
vertices by triangles preserves this value exactly when the unexpanded
vertices contain an independent set of size four.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

A complex flow on a graph $G$ assigns a vector $f(uv)\in\mathbb C$
to each oriented edge, with $f(vu)=-f(uv)$ and
$\sum_{u\sim v}f(vu)=0$ at every vertex $v$. Thomassen~\bothcite[-3pt]{Th14}
studied these flows in the setting of group flows. The \emph{complex
flow number} $\phic(G)$ is the infimum of the $r$ for which a flow
satisfies $1\le |f(e)|\le r-1$ on every edge. Equivalently,
\[
  \phic(G)=1+\inf_f\rad(f), \qquad
  \rad(f)=\frac{\max_e |f(e)|}{\min_e |f(e)|},
\]
where $f$ ranges over the nowhere-zero complex flows on $G$.

Mattiolo, Mazzuoccolo, Rajn\'ik and Tabarelli~\bothcite[-6pt]{MMRT23}
write $\phi_2$ for the complex flow number. For the Petersen graph
$P$ they constructed a flow with edge lengths $1,\sqrt{4/3},\sqrt{7/3}$
and conjectured its optimality (Proposition~15 and Conjecture~16
of the preprint).

\begin{theorem}\label{thm:main}
For every nowhere-zero complex flow $f$ on $P$,
\[
  \rad(f)\ge\sqrt{7/3},\qquad \phic(P)=\phi_2(P)=1+\sqrt{7/3}.
\]
The flows with $\rad(f)=\sqrt{7/3}$ form a single orbit under graph
automorphisms, positive scalings and orthogonal maps of the plane.
\end{theorem}

The odd-girth bound of the same authors~\bothcite[-11pt]{MMRT24} gives
$\phic(P)\ge 1+2\sin(\pi/5)$ from a single pentagon. We use all
twelve pentagons to find a nine-cycle whose chords force three
arcs of the flow polygon to subtend equal angles.

\section{A cycle with nine positive turns}

Put $R=\sqrt{7/3}$. Let $f$ be a nowhere-zero flow on $P$ with
$\rad(f)\le R$. Scale it so that its shortest edge has length $1$.
Then $1\le |f(e)|\le R$ on every edge. The \emph{turn} on a directed path
$uvw$ is the signed angle from $f(uv)$ to $f(vw)$ in
$(-180^\circ,180^\circ)$. Placed head to tail, the three outward
vectors at $v$ form a \emph{flow triangle}~\citep[Proposition~14]{MMRT23}.
The magnitude of the turn is the interior angle between the sides
for $uv$ and $vw$. Every angle $\theta$ of a triangle with sides in
$[1,R]$ satisfies
\begin{equation}\label{eq:basic}
  -\tfrac16\le\cos\theta\le\tfrac{11}{14},\qquad
  a\le\theta<100^\circ,\qquad a=\arccos\tfrac{11}{14}.
\end{equation}
Indeed, the numerator in the cosine rule is at least $-1/3$ and
the denominator at least $2$. For the maximum, set the opposite
side to $1$. The cosine is then convex in each adjacent side
separately, so its maximum is at a corner of $[1,R]^2$.
Here $a>38^\circ$ and $\sin 10^\circ>1/6$.

The sum of the turns around any cycle is a multiple of $360^\circ$.
At a vertex, cyclically permuting the three neighbours preserves the
sign of the turn through the first two, since the outward vectors
sum to zero and their pairwise determinants in cyclic order agree.
Interchanging two neighbours reverses the sign.

\begin{lemma}\label{lem:cycle}
We can label the vertices of $P$ as $s,u_i,v_i,w_i$ for
$i\in\mathbb Z/3\mathbb Z$ so that the cycle
\[
  u_0v_0w_0\,u_1v_1w_1\,u_2v_2w_2\,u_0
\]
has nine positive turns of sum $360^\circ$. The remaining edges are
$su_i$ and $v_iw_{i+1}$.
\end{lemma}

\begin{proof}
Suppose a pentagon has four positive turns and one negative turn
$-\psi$. Their sum is positive by \eqref{eq:basic}. For a turn $\varphi$
next to $-\psi$, place the two flow triangles on opposite sides
of their common edge $AB$ as positively oriented triangles $ABC$
and $BAD$ with $\angle BAC=\varphi$ and $\angle ABD=\psi$.
Lemma~2 of Mattiolo and Rajn\'ik~\bothcite{MR26} gives
$\varphi-\psi\le 3\arcsin(R/2)-90^\circ<60^\circ$, since
$2\arcsin(R/2)$ is an angle of the triangle with sides $1,1,R$.
The other three turns sum to less than $300^\circ$, a contradiction.
Reversal excludes the opposite split.

Each edge lies in four pentagons, one for each choice of how to
continue at its two ends. Indeed, each path of length three closes
uniquely to a pentagon, by the girth and diameter of $P$. The signs
at the two ends differ in two of the four choices. Thus the twelve
pentagons have $30$ sign changes in total. Some pentagon has four
changes. Choosing its direction and initial vertex, we may write
its signs as $+-+-+$.

\Needspace{6\baselineskip}
Label this pentagon $A_0\ldots A_4$ and the remaining vertices $B_i$
with $A_iB_i$ an edge, now using indices modulo five. Girth five
forces the edges $B_iB_{i+2}$. Let $x_i,y_i$ be the signs along the
$A$- and $B$-pentagons in steps $+1,+2$, respectively. On the cycle
$A_{i-1}A_iA_{i+1}B_{i+1}B_{i-1}$ the signs are
\begin{equation}\label{eq:pent}
  -x_{i-1},\ x_i,\ -x_{i+1},\ y_{i+1},\ y_{i-1}.
\end{equation}
For $i=1,2,3$ the first three agree. The forbidden split gives
$y_0=y_2=y_4$ and $y_1=y_3$. If $y_0=-$ or $y_1=+$, the cycle
for $i=1$ or $2$, respectively, has constant sign. In the remaining
case $y=x$, the cycle $B_0B_2B_4A_4A_0$ has signs $-+---$,
a contradiction.

Relabel the graph with this constant-sign pentagon as the inner
pentagon, choosing its direction so that $y_i=-$ for all $i$.
The signs on $B_{i-2}B_iB_{i+2}A_{i+2}A_{i-2}$ are
$+,-,+,-x_{i+2},-x_{i-2}$. Thus consecutive $x$'s cannot both
be negative. Nor can all be positive, by \eqref{eq:pent}. With the
forbidden split this leaves exactly two nonconsecutive negative
signs. Shifting indices gives $x=+-+-+$.

Returning to indices modulo three for $u_i,v_i,w_i$, take $s=B_2$
and read the nine vertices of the cycle in order as
\[
  B_4\,B_1\,A_1\quad A_2\,A_3\,B_3\quad B_0\,A_0\,A_4 .
\]
The signs above give positive turns throughout. The other
positive turns lie on the three pentagons
$u_iw_{i-1}v_{i+1}u_{i+1}s$ and the hexagon
$v_0w_1v_1w_2v_2w_0$. These five cycles use each positive turn
once. At each vertex the three magnitudes sum to $180^\circ$,
the angle sum of its flow triangle. Thus the five cycles share
$10\cdot180^\circ$, each receiving a positive multiple of
$360^\circ$. Each receives exactly $360^\circ$.
\end{proof}

\section{Three arcs and three chords}

The positive turns give a cyclic order at each vertex. The five
cycles in the proof of \cref{lem:cycle} bound faces of lengths
$5,5,5,6,9$ in the resulting orientable embedding. Since
$10-15+5=0$, the surface is a torus. This is the embedding dual
to the flow triangulation in \citep[Figure~2 and p.~12 of the preprint]{MMRT23}.

As in the wheel construction~\citep[Section~2]{MMRT24}, join the
successive flow values $X_i,Y_i,Z_i$ on $u_iv_i,v_iw_i,w_iu_{i+1}$
to form a polygon about the origin $O$. Each step is the inward flow on
the third edge at the common vertex. A chord gives two opposite
steps, so for $v_iw_{i+1}$ we have
\begin{equation}\label{eq:chord}
  Y_i-X_i=Y_{i+1}-Z_{i+1}.
\end{equation}

Thus the sides $Y_iX_i$ and $Y_{i+1}Z_{i+1}$ are equal and parallel.
Their angles with the inward radii determine $\angle Y_i O Y_{i+1}$.

The vertices lie in the annulus $1\le |z|\le R$. By \cref{lem:cycle}
their anticlockwise order is the order of the nine-cycle.
Call $Y_i Z_i X_{i+1}Y_{i+1}$ \emph{arc $i$}. Its angle $H_i$
is the sum of three turns at $O$, each at least $a$. Measure the
excess over $3a$ in units of $U=120^\circ-3a$, so
\[
  H_i=3a+Uh_i,\qquad h_i\ge0,\qquad h_0+h_1+h_2=3.
\]
We shall show that the three arcs share the excess equally.

\begin{center}
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\definecolor{chord0}{HTML}{007571}
\definecolor{chord1}{HTML}{B45412}
\definecolor{chord2}{HTML}{6455A2}
\begin{scope}[xshift=-3cm]
\foreach \i in {0,1,2}{
  \coordinate (u\i) at ({120*\i-45}:1.99);
  \coordinate (v\i) at ({120*\i}:1.99);
  \coordinate (w\i) at ({120*\i+30}:1.99);
  \node at ({120*\i-45}:2.32) {$u_{\i}$};
  \node at ({120*\i}:2.32) {$v_{\i}$};
  \node at ({120*\i+30}:2.32) {$w_{\i}$};
  \draw[black!65] (0,0)--(u\i);
}
\draw[thick] (u0)--(v0)--(w0)--(u1)--(v1)--(w1)--(u2)--(v2)--(w2)--cycle;
\foreach \i/\j in {0/1,1/2,2/0}{
  \draw[chord\i,very thick,preaction={draw=white,line width=2.7pt}] (v\i)--(w\j);
  \foreach \k in {u,v,w} \fill (\k\i) circle(1.7pt);
}
\fill (0,0) circle(1.7pt) node[above left=0.25pt] {$s$};
\end{scope}
\begin{scope}[xshift=3cm]
\draw[black!30,densely dashed] (0,0) circle(2);
\foreach \i in {0,1,2}{
  \coordinate (X\i) at ({120*\i-40.8934}:1.51186);
  \coordinate (Y\i) at ({120*\i}:2);
  \coordinate (Z\i) at ({120*\i+38.2132}:2);
  \node at ({120*\i-40.8934}:1.15) {$X_{\i}$};
  \node at ({120*\i}:2.35) {$Y_{\i}$};
  \node at ({120*\i+38.2132}:2.35) {$Z_{\i}$};
  \draw[black!45] (0,0)--(Y\i);
}
\foreach \i/\j in {0/1,1/2,2/0}{
  \draw[thick] (Z\i)--(X\j);
  \draw[chord\i,very thick] (X\i)--(Y\i) (Y\j)--(Z\j);
  \foreach \k in {X,Y,Z} \fill (\k\i) circle(1.7pt);
}
\fill (0,0) circle(1.3pt) node[left=1pt] {$O$};
\end{scope}
\end{tikzpicture}

\small The nine-cycle and the polygon of flow values at equality.
Each chord has the colour of the two sides in \eqref{eq:chord}.
\end{center}

For a side incident with $Y_i$, let $\alpha$ be its angle with
$Y_iO$. Define its signed angular deficit $p$ by
\begin{equation}\label{eq:number}
  p=\frac{\gamma-\alpha}{U},\qquad
  \gamma=90^\circ-a/2,\qquad M=\frac{2\gamma-120^\circ}{U}.
\end{equation}
Thus $p=0$ for a unit side joining two points of modulus $R$.
Let $p_i\ge q_i$ be the two deficits of chord $i$, on $Y_iX_i$ and
$Y_{i+1}Z_{i+1}$ in some order. Break ties arbitrarily. The vector
in \eqref{eq:chord} lies anticlockwise from $OY_i$ and clockwise from
$OY_{i+1}$, making the two angles $\alpha$ with these rays. Their
sum is $H_i$, so
\begin{equation}\label{eq:sum}
  p_i+q_i=M+1-h_i.
\end{equation}
The two sides corresponding to chord $i$ lie on the two other
arcs, one on each. By \eqref{eq:sum}, a small excess on arc $i$
forces a large deficit on at least one of the other arcs. The next
lemma bounds the excess on that arc from below. Its middle side
gives a stronger bound when both deficits are large.

\begin{lemma}\label{lem:arcbound}
There is a function $g\colon\R\to[0,1]$ vanishing only at $0$,
with $g(-t)$ nondecreasing for $t\ge0$, such that for an arc $i$
whose first and last sides have deficits $p,q$,
\begin{align}
  h_i&\ge g(p)+g(q),\label{eq:single}\\
  h_i&\ge\tfrac13\bigl(\min\{p,10/3\}+\min\{q,10/3\}\bigr)
           &&\text{if }p,q\ge1.\label{eq:double}
\end{align}
Here $4<M<4.1$. On $[0,M]$ the function is increasing and concave,
with
\[
  g(3/2)>\tfrac{11}{20},\qquad
  g(M-1)>\tfrac{11}{12},\qquad g(M)=1.
\]
For $t\ge0$ we have $g(M+t)\ge0.74$, and for $x,y\ge0$,
\begin{equation}\label{eq:tail}
   1-g(M+x+y)\le \tfrac16 x+\tfrac34 g(-y),
\end{equation}
strictly if $x+y>0$.
\end{lemma}

We prove these estimates in \cref{sec:geometry}.

\begin{lemma}\label{lem:balance}
Each arc contains exactly one of the three sides marked $p_i$.
Moreover $h_i=1$, $p_i=M$ and $q_i=0$ for each $i$.
\end{lemma}

\begin{proof}
Write $d_i=h_i-1$, so $\sum d_i=0$ and $p_i+q_i=M-d_i$.
We first record that
\begin{equation}\label{eq:own}
  g(p_i)+g(q_i)\ge 1-d_i/6\qquad (0\le d_i\le2).
\end{equation}
Indeed, concavity gives $g(M-2)>2/3$ by interpolation between
$3/2$ and $M-1$ since $M>4$. Thus $g(M-d_i)\ge1-d_i/6$.
If both numbers are nonnegative, their contributions sum to at
least $g(M-d_i)$ by concavity. If $q_i<0$ and $p_i\le M$, use
monotonicity. For $p_i>M$, apply \eqref{eq:tail} with $x=0$ and
$y=p_i-M\le -q_i$, using that $g(-t)$ is nondecreasing for $t\ge0$.

\smallskip
\noindent\emph{The larger deficits lie on distinct arcs.}
Suppose arc $i$ contains $p_j,p_k$ from the other two chords.
With $h=h_i$ and $m(t)=\min\{t,10/3\}$, \eqref{eq:sum} gives
\[
  m(p_j)\ge (M+1-h_j)/2>1,
\]
and similarly for $k$. Adding and using \eqref{eq:double} gives
$6h\ge2M-1+h$, so $h>7/5$. Hence
\[
  p_j+q_j=M+1-h_j\ge M-2+h>10/3
\]
and likewise for $k$. Writing $t_+=\max\{t,0\}$, we have
$(q_j)_+\ge10/3-m(p_j)$. Thus $(q_j)_++(q_k)_+\ge20/3-3h$
by \eqref{eq:double}.
For $0\le t\le(M+1)/2$, interpolation between $0,3/2,M-1$
gives $g(t)\ge 3t/10$. Both $q_j$ and $q_k$ are at most $(M+1)/2$.
The two remaining arcs contain both sides of chord $i$ and the
sides marked $q_j,q_k$. By \eqref{eq:single} and \eqref{eq:own},
\[
  3\ge h+1-\frac{h-1}{6}+\frac3{10}(20/3-3h)_+ .
\]
The right side has minimum $163/54>3$ at $h=20/9$. This proves
the first assertion.

\smallskip
\noindent\emph{The three arcs have equal angles.}
We now have $h_i\ge g(p_j)$ for some $j$, each $j$ occurring once.
Since $p_j\ge(M-2)/2>1$, we have $h_i>11/30$ for every $i$.
Now $h_j<3-22/30$, whence $p_j>41/30$. Interpolating again
gives $h_i>(11/30)(41/30)>1/2$. In particular $h_i<2$.

We can now use a sharper bound for $-1\le d_i\le1$, namely
\begin{equation}\label{eq:balance}
  1-g(p_i)\le \frac{(d_i)_+}{12}
               +\frac{(-d_i)_+}{6}+\frac34 g(q_i),
\end{equation}
with equality only when $d_i=q_i=0$.
If $p_i>M$, split $p_i-M=-d_i-q_i$ into nonnegative parts at
most $(-d_i)_+$ and $(-q_i)_+$ and use \eqref{eq:tail}.
If $p_i\le M$ and $q_i<0$, use $p_i>M-d_i$ and interpolate
between $M-1$ and $M$.

It remains to consider $0\le q_i\le p_i\le M$. Set
$S=M-(d_i)_+$. By monotonicity we may reduce the two numbers
proportionally to have sum $S$. On $0\le t\le S/2$ the concave
function $g(S-t)+\tfrac34g(t)$ has minimum at $0$ or $S/2$.
At $0$ its value is at least $1-(M-S)/12$, strictly for $S<M$.
At $S/2$ its value is $\tfrac74g(S/2)$, strictly above the same
line by concavity in $S$. At $S=M-1$ use $g(3/2)>11/20$,
and at $S=M$ use $g(M/2)\ge g(2)>4/7$ by interpolation.
This proves \eqref{eq:balance}.

Finally put $D=\sum_i(d_i)_+=\sum_i(-d_i)_+$ and
$L=\sum_i(1-g(p_i))$. The three bounds $h_i\ge g(p_j)$ give
$D\le L$, since $g\le1$. Summing \eqref{eq:single} gives
$\sum_i g(q_i)\le L$. Thus \eqref{eq:balance} yields
\[
  L\le\tfrac14 D+\tfrac34\sum_i g(q_i)\le L.
\]
Equality holds throughout, forcing $d_i=q_i=0$ for every $i$.
Equation \eqref{eq:sum} now gives $p_i=M$.
\end{proof}

\section{The triangle estimates}\label{sec:geometry}

Write
\[
  W(x,z)=\arccos\frac{x^2+z^2-1}{2xz}\qquad(1\le x,z\le R).
\]
This is the least angle at $O$ between points of moduli $x,z$ at
distance at least $1$. In particular $W(R,R)=a$. We use
\begin{equation}\label{eq:cross}
  W(x,z)\ge W(x,R)+W(R,z)-a,
\end{equation}
which follows by integrating
$W_{xz}=1/(x^2z^2\sin^3 W)>0$ over $[x,R]\times[z,R]$.
All derivatives below use radians.

Consider one of the two outer sides of an arc. Write $Y$ for its
end of type $Y_i$, $X$ for the other end, $x=|X|$,
$\alpha=\angle OYX$ and $t=\angle YOX$. Put
\[
 b=\arcsin(1/R),\quad c=\arccos(R/2),\quad
 N=(\gamma-c)/U,\quad \lambda=N-M.
\]
Since $\sin(a/2)=1/(2R)$, we have
$\sin(30^\circ+a/2)=\cos b$. Thus $a+2b=120^\circ$ and
$\gamma-MU=90^\circ-b$.

For $0\le p\le N$ draw a side of length $1$ from a point at
distance $R$ from $O$, at angle $\alpha=\gamma-Up$ to the inward
radius. The other end has modulus $r(p)$ and the angle at $O$ is
$T(p)$, where
\begin{equation}\label{eq:model}
  r(p)^2=1+R^2-2R\cos\alpha,\quad
  T(p)=\arctan\frac{\sin\alpha}{R-\cos\alpha}.
\end{equation}
Thus $T(p)=W(r(p),R)$. At $p=0,M,N$ the radii are
$R,\sqrt{4/3},1$ and the angles are $a,b,c$, respectively.
For $p>N$ keep $r=1$ and $T=c$.

\begin{lemma}\label{lem:replace}
For a side with deficit $p\ge0$ and every $1\le z\le R$,
\[
  t+W(x,z)\ge T(p)+W(r(p),z).
\]
Equality requires $t=T(p)$ and $x=r(p)$.
\end{lemma}

\begin{proof}
Set $\alpha_0=\max\{\alpha,c\}$ and abbreviate $T=T(p)$, $r=r(p)$.
By the sine rule and $|Y|\le R$, $|X-Y|\ge1$,
\begin{equation}\label{eq:sine}
  \frac{\sin\alpha_0}{\sin t}\le x\le
       \frac{R\sin\alpha_0}{\sin(\alpha_0+t)} .
\end{equation}
Indeed this holds first with $\alpha$ in place of $\alpha_0$.
The upper bound increases with $\alpha$. If $\alpha<c$, its value
at $c$ is at least $x\ge1$, so $\sin(c+t)\le R\sin c=\sin(2c)$.
Hence $t\ge c$, giving the lower bound as well since
$t\le360^\circ-8a<55^\circ$.

The two bounds in \eqref{eq:sine} coincide at $t=T$, with value $r$.
Their order gives $t\ge T$ since $\sin(\alpha_0+t)/\sin t$
decreases with $t$. Taking logarithms and using
$t\ge a$ and $\alpha_0+t<126^\circ$ gives
\[
  -\tfrac43(t-T)\le\log(x/r)\le\tfrac34(t-T).
\]
Indeed the derivatives of the logarithms are $-\cot t>-4/3$
and $-\cot(\alpha_0+t)<3/4$, respectively.
By the cosine rule, $xW_x$ is minus the cotangent of the angle
opposite $z$ in the triangle of sides $x,z,1$. Thus
$-4/3<xW_x<1/5$ by \eqref{eq:basic}. Integrating with respect to
$\log x$ gives $W(r,z)-W(x,z)<t-T$ when $t>T$, whether $x\ge r$
or $x<r$. For $t=T$, \eqref{eq:sine} forces $x=r$.
\end{proof}

\begin{proof}[Proof of \cref{lem:arcbound}]
Define
\[
 g(p)=
 \begin{cases}
  2(T(p)-a)/U,&p\ge0,\\
  0.35\min\{-p/\lambda,1\},&p<0.
 \end{cases}
\]
For $p\ge0$, \cref{lem:replace} with $z=R$ gives
\begin{equation}\label{eq:half}
 t+W(x,R)\ge 2a+Ug(p).
\end{equation}
For $p<0$ the sine rule gives $t\ge\arcsin(\sin\alpha/R)$.
This last function is concave in $\alpha$ and equals $a$ at
$\gamma$. At $\gamma+\lambda U=120^\circ-c<80^\circ$ its value exceeds
$a+0.35U$. By symmetry about $90^\circ$ it stays above this bound
up to $100^\circ$.
Thus $t\ge a+Ug(p)$ for $p<0$, proving \eqref{eq:half} also in
this case. Apply \eqref{eq:half} at both ends of the arc, and use
\eqref{eq:cross} on the middle side to obtain \eqref{eq:single}.

To see the shape of $g$, put $K=R^2-1=4/3$. With primes denoting
derivatives with respect to $Up$ on $[0,NU]$, \eqref{eq:model} gives
\begin{equation}\label{eq:derivatives}
  T'=\tfrac12(1-K/r^2),\quad T''=Kr'/r^3,\quad
  r'=-\sin(\alpha+T),\quad r''=\frac{K^2-r^4}{4r^3}.
\end{equation}
Hence $T$ is strictly concave up to $N$ with maximum $b$ at $M$,
and $g(M)=1$ since $2(b-a)=U$. We use the bounds
\begin{equation}\label{eq:constants}
\begin{gathered}
  4<M<4.1,\quad \lambda>1.6,\quad g(N)>0.74,\\
  T(3/2)>39.70^\circ,\quad T(M-1)>40.68^\circ,\\
  r(1)<1.44,\qquad r(10/3)<1.23.
\end{gathered}
\end{equation}
The middle line gives $g(3/2)>11/20$ and $g(M-1)>11/12$.
Concavity on $[M,N]$ and constancy beyond $N$ give
\[
  1-g(M+x+y)\le 0.26\bigl(x/\lambda+\min\{y/\lambda,1\}\bigr).
\]
As $0.26/1.6<1/6$ and $0.26<\tfrac34\cdot0.35$, this proves
\eqref{eq:tail}.

It remains to prove \eqref{eq:double}. Applying \cref{lem:replace}
to the two outer sides in succession gives
\[
  Uh_i\ge F(p,q):=T(p)+W(r(p),r(q))+T(q)-3a.
\]
The right side is separately concave on $[0,N]^2$. Indeed,
$W_{xx}\le0$ by the cosine rule, since $\cos W$ is convex in $x$
and $\arccos$ is decreasing and concave on $[0,1]$. Also
$|W_x|<4/3$ and $|K^2-r^4|\le11/3$. Since $1\le r\le R$,
\[
  (r')^2=1-\frac{(r-K/r)^2}{4}\ge\frac{25}{28},
  \qquad -r'>11/12.
\]
Thus $r^3(T''+W_xr'')<-11/9+11/9=0$ by \eqref{eq:derivatives}.

Since the functions are constant past $N$, and the claimed lower
bound is piecewise linear in each variable, we need only consider
$p,q\in\{1,10/3,N\}$. At $(1,1)$ use \eqref{eq:cross} and
$g(1)>11/30$. For either larger argument the radius is in $[1,1.23]$
and $g$ is at least $0.74$. The cosine rule at the corners gives
\[
\begin{array}{ll}
 W(x,z)>43.05^\circ>a+0.9U
   & (1\le x\le1.44,\ 1\le z\le1.23),\\
 W(x,z)>47^\circ>a+1.5U
   & (1\le x,z\le1.23).
\end{array}
\]
With one larger argument this yields
$F/U>(11/30+0.74)/2+0.9>13/9$, and with two it yields
$F/U>0.74+1.5>20/9$, as required.
\end{proof}

\Needspace{8\baselineskip}
\paragraph{Trigonometric comparisons.}
The cosine rule gives $38.213^\circ<a<38.214^\circ$ and
$40.202^\circ<c<40.204^\circ$. For \eqref{eq:constants} use
$T(p)>v$ precisely when $\sin(\gamma-Up+v)>R\sin v$ for the two
angles $v$ there. For $p<0$ we used
$\sin(120^\circ-c)>R\sin(40.10^\circ)$. These comparisons and
the corner bounds use only sines and cosines. On $[0,\pi/2]$
their Taylor polynomials of degrees $11$ and $12$, respectively,
have errors below $10^{-7}$. It suffices to take
$1.527525<R<1.527526$ and $3.1415926<\pi<3.1415927$.

\section{Equality}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{lem:balance}, sending $i$ to the index of the arc
containing the side marked $p_i$ gives a permutation without fixed
points. The two possible
orders are interchanged by reversing the cycle and reflecting the
plane. The reversal fixes $s$ and sends $(u_i,v_i,w_i)$ to
$(u_{-i},w_{-i-1},v_{-i-1})$. We may therefore take $Y_iX_i$ to
have deficit $M$ and $Y_iZ_i$ to have deficit $0$ throughout.

Every arc attains equality in \eqref{eq:single}, since
$g(M)+g(0)=1$. Thus both uses of \eqref{eq:half} are equalities.
By \cref{lem:replace} the moduli of $X_i,Z_i$ are $\sqrt{4/3},R$
and their angular distances from $Y_i$ are $b,a$, respectively.
Equality in both bounds of \eqref{eq:sine} gives $|Y_i|=R$ and
unit length for both outer sides. The $Y_i$ are $120^\circ$ apart.
Rotate so that $Y_0=R$.
Writing $\omega=e^{2\pi\mathrm i/3}$, we obtain
\[
  X_i=\sqrt{4/3}\,e^{-\mathrm i b}\omega^i,\qquad
  Y_i=R\omega^i,\qquad Z_i=R e^{\mathrm i a}\omega^i .
\]
Conservation determines the other six values. Each chord has
length $1$, and each edge $u_is$ has length $|Z_{i-1}-X_i|=1$
since $120^\circ-a-b=b$ and $R\cos b=\sqrt{4/3}$.

Thus the normalised flow has six edges of length $1$, three of
length $\sqrt{4/3}$ and six of length $R$. It follows that
$\rad(f)=R$. The construction in \citep{MMRT23} attains this ratio,
and the formula above proves uniqueness up to the stated symmetries.
\end{proof}

\Cref{thm:main} also answers Question~1 of G\'aborik~\bothcite{Ga25}
for $P$ on the torus. He asks whether an optimal flow can give a
tessellation on a prescribed surface. His Figure~3 shows the same
flow triangulation as \citep[Figure~2]{MMRT23}. To see the tessellation,
orient all flow triangles consistently and glue the sides for each edge by translation.
The corners around each vertex of the dual triangulation follow
one of the five cycles in the proof of \cref{lem:cycle}. Each angle
sum is $360^\circ$, so the torus is flat and the triangles lift to
a tiling of the plane.

\section{Triangle expansions}\label{sec:expansion}

Form $P_S$ by expanding each vertex of $S\subseteq V(P)$ into
a triangle, attaching the three old edges to distinct vertices.
A single expansion gives $J_3$, the first graph in the Flower family
of Isaacs~\bothcite{Is75} (Section~4.1). For the full expansion $P_\Delta$,
Mattiolo et al.~\citep[p.~11 of the preprint]{MMRT23} report that
they could not extend their flow at the same ratio.

\begin{theorem}\label{thm:expansion}
We have $\phic(P_S)=\phic(P)$ if and only if $V(P)\setminus S$
contains four pairwise nonadjacent vertices. Otherwise
$\phic(P_S)>\phic(P)$.
\end{theorem}

\begin{proof}
Contracting the new triangles preserves conservation, so
$\phic(P_S)\ge\phic(P)$. In case of equality, compactness gives a
flow with lengths in $[1,R]$. Its contraction is optimal. By
\cref{thm:main} we may label $P$ as in Section~5. This gives the following triples of
edge lengths at the vertices of $P$.
\[
  \begin{array}{c|c}
    \text{Vertex} & \text{Incident lengths}\\ \hline
    s & 1,\ 1,\ 1\\
    w_i & 1,\ R,\ R\\
    u_i,\ v_i & 1,\ \sqrt{4/3},\ R
  \end{array}
\]

Write $x_1,x_2,x_3$ for the flow values around a new triangle,
oriented cyclically. The outward values on the old edges are
$x_3-x_1,x_1-x_2,x_2-x_3$. Thus the sides of $x_1x_2x_3$ have
the lengths in one row of the table, and all six distances among
$0,x_1,x_2,x_3$ lie in $[1,R]$.

These four points form a convex quadrilateral. Three collinear
points would span at least $2$. At an interior point three angles
below $100^\circ$ would sum to $360^\circ$, by \eqref{eq:basic}.
The diagonal from $0$ therefore splits one angle of $x_1x_2x_3$
into two angles of at least $a$ each. The largest angles in the
first two rows are $60^\circ$ and $90^\circ-a/2$, both less than
$2a$. Hence the independent set $\{s,w_0,w_1,w_2\}$ remains
unexpanded.

Conversely, suppose $V(P)\setminus S$ contains an independent
set of size four. We may map it to $\{s,w_0,w_1,w_2\}$ by an
automorphism. Model $P$ by pairs from a five-element set, with
disjoint pairs adjacent. Four pairwise intersecting pairs share
an element, since $\{1,2\},\{1,3\},\{2,3\}$ admit no fourth pair.
Permuting the elements gives the desired automorphism.

Use this labelling for the optimal flow of \cref{thm:main}.
At each vertex in $S$, order the outward values as $p,q,-p-q$
with $|p|=1$, $|q|=\sqrt{4/3}$ and $|p+q|=R$. Then $p\perp q$,
so $|q-p|=R$. Taking
\[
   (x_1,x_2,x_3)=(q-p,-p,q)
\]
gives exactly the three required differences. This extends the
flow independently at each vertex in $S$.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}
The full expansion and the first Flower graph satisfy
\[
  \phic(P_\Delta)>\phic(P)=\phic(J_3)=1+\sqrt{7/3}.
\]
\end{corollary}

\begin{proof}
In $P_\Delta$ no vertex of $P$ remains unexpanded. For $J_3$,
vertex transitivity lets us expand $u_0$, leaving the independent
set $\{s,w_0,w_1,w_2\}$ intact. Both claims follow from
\cref{thm:expansion}.
\end{proof}

For comparison, Mattiolo and Rajn\'ik~\citep[Theorem~1]{MR26}
proved that $\phic(J_n)\ge 1+2\sin(5\pi/22)$ for all odd $n\ge3$.

\Needspace{7\baselineskip}
\begingroup
\setlength{\bibsep}{2pt}
\titlespacing*{\section}{0pt}{10pt}{5pt}

\endgroup

\end{document}